\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=0.74in,right=0.74in,top=0.58in,bottom=0.58in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Rowland's binomial coefficient conjecture and a squarefree generalization},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\fracpart}{frac}
\DeclareMathOperator{\bmodop}{mod}

\title{Rowland's binomial coefficient conjecture and a squarefree generalization}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove Conjecture~2 of Eric Rowland (\emph{Two binomial coefficient conjectures}, arXiv:1102.1464, 2011), which characterizes when $\frac{2}{n}\binom{n}{2p} - \frac{(p+1)(n_1-1)}{p}\delta_{p\mid n}$ is an odd integer for an odd prime $p$ and $n\ge 1$. The proof shows that this parity condition is simply the parity of $\binom{n-1}{2p-1}$, and hence reduces by Lucas's theorem modulo $2$ to a single bitwise test $(n-1)\mathbin{\&}(2p-1) = 2p-1$, answering Rowland's question on fast membership testing. Moreover, Rowland's truncated-shift sum in base $2$ is shown by a telescoping identity to equal in $\mathbb{N}$ (not only modulo $2^{\lfloor\log_2(2p)\rfloor+1}$) the bit-spread map inserting the binary digits of $j$ into the zero-bit positions of $2p-1$. We also answer Rowland's question at the end of Section~3 regarding $\fracpart\bigl(\frac{1}{n}\binom{n}{pq}\bigr)$ by giving a partial-fraction formula, periodicity, and the exact natural density of $\{n\ge 1 : n\mid \binom{n}{m}\}$ for every squarefree integer $m\ge 1$. All results are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For integers $n,m\ge 1$, the absorption identity
\begin{equation}\label{eq:absorb}
\frac{1}{n}\binom{n}{m} = \frac{1}{m}\binom{n-1}{m-1}
\end{equation}
links the residue of $\binom{n}{m}$ modulo $n$ to the fractional part $\fracpart\bigl(\frac{1}{n}\binom{n}{m}\bigr) = \frac{1}{n}\binom{n}{m} - \bigl\lfloor\frac{1}{n}\binom{n}{m}\bigr\rfloor$, since $\binom{n}{m}\equiv n\fracpart\bigl(\frac{1}{n}\binom{n}{m}\bigr)\pmod n$ and $n\mid\binom{n}{m}$ if and only if $m\mid\binom{n-1}{m-1}$. Using a periodicity theorem of Lu and Tsai~\cite{lutsai}, Rowland~\cite[Section~3]{rowland} observed that $\fracpart\bigl(\frac{1}{n}\binom{n}{m}\bigr)$ is periodic in $n\ge 1$, computed it for $m=p$, and formulated an empirical conjecture for $m=2p$ ($p$ an odd prime).

Let $p\ne 2$ be a prime, $m=2p$, $l=\lfloor\log_2(2p)\rfloor$, and let $m_l m_{l-1}\cdots m_1 m_0$ be the standard base-$2$ representation of $m$. Following~\cite{rowland}, write $|x|_0$ for the number of zeros in the standard binary representation of $x\ge 0$ (with no leading zeros, so $|0|_0 = 0$), $\bmodop(a,b)$ for the unique residue $x\equiv a\pmod b$ in $[0,b)$, $n_1 = \lfloor n/p\rfloor \bmod p$ for the $p^1$-digit of $n$ in base $p$, and $\delta_S\in\{0,1\}$ for the indicator of a statement $S$. Rowland's Conjecture~2 asserts that for every $n\ge 1$,
\begin{equation}\label{eq:rowland-expr}
D_p(n) := \frac{2}{n}\binom{n}{2p} - \frac{(p+1)(n_1-1)}{p}\delta_{p\mid n}
\end{equation}
is an odd integer if and only if there exists $0\le j < 2^{|2p|_0}$ such that
\begin{equation}\label{eq:rowland-cong}
n \equiv 2p + \sum_{i=0}^{l} \left\lfloor \frac{j}{2^{|\bmodop(2p,2^{i+1})|_0 - \delta_{i=1}}} \right\rfloor m_i 2^i \pmod{2^{l+1}}.
\end{equation}
At the end of Section~3, Rowland remarks that there is no obvious way to test quickly whether an appropriate $j$ exists for a given $n$, and asks whether the result generalizes to $\fracpart\bigl(\frac{1}{n}\binom{n}{pq}\bigr)$.

\newpage
We resolve Conjecture~2 and both follow-up questions completely:
\begin{itemize}\setlength{\itemsep}{2pt}
\item For every squarefree $m\ge 1$ (in particular $m=pq$ for distinct primes $p\ne q$), we express $\fracpart\bigl(\frac{1}{n}\binom{n}{m}\bigr)$ explicitly as the fractional part of a sum of local terms over primes $p\mid\gcd(m,n)$ (Theorem~\ref{thm:sqfree}), establish periodicity with period $P_m = \prod_{p\mid m} p^{\lfloor\log_p(m-1)\rfloor+1}$, and compute the exact count per period and natural density of $\{n\ge 1 : n\mid\binom{n}{m}\}$ (Theorem~\ref{thm:density}).
\item For $m=2p$ ($p$ odd prime), $D_p(n)$ is always an integer, and $D_p(n)$ is odd if and only if $\binom{n-1}{2p-1}$ is odd, equivalently $(n-1)\mathbin{\&}(2p-1) = 2p-1$, where $\&$ denotes bitwise conjunction (Theorem~\ref{thm:conj2}).
\item Rowland's truncated-shift sum in~\eqref{eq:rowland-cong} equals in $\mathbb{N}$ the bit-spread of $j$ into the zero-bit positions of $2p-1$ (Lemma~\ref{lem:spread}), yielding an immediate proof of~\eqref{eq:rowland-cong}; combining Theorem~\ref{thm:density}(b) with the zero-bit count gives the exact period count for $n\mid\binom{n}{2p}$ (Corollary~\ref{cor:2p-density}).
\end{itemize}
All theorems are formally verified in Lean~4 (v4.36.0) with Mathlib v4.36.0.

\section{The squarefree partial-fraction formula}
For any integer $m\ge 1$ and prime $p\mid m$, when $m$ is squarefree we have $\gcd(m/p,p)=1$, so there is a unique integer $u_{m,p}\in\{0,\dots,p-1\}$ with $u_{m,p}(m/p)\equiv 1\pmod p$.

\begin{theorem}\label{thm:sqfree}
Let $m\ge 1$ be squarefree and let $n\ge 1$. Then
\[
\fracpart\!\left(\frac{1}{n}\binom{n}{m}\right)
= \fracpart\!\left(\sum_{p\mid\gcd(m,n)} \frac{u_{m,p}}{p}\binom{n/p - 1}{m/p - 1}\right).
\]
In particular, for distinct primes $p\ne q$,
\[
\fracpart\!\left(\frac{1}{n}\binom{n}{pq}\right)
= \fracpart\!\left(\delta_{p\mid n}\frac{u_{pq,p}}{p}\binom{n/p-1}{q-1}
  + \delta_{q\mid n}\frac{u_{pq,q}}{q}\binom{n/q-1}{p-1}\right),
\]
where any summand whose indicator $\delta$ vanishes is understood to be $0$.
\end{theorem}

\begin{proof}
Set $S = \sum_{p\mid m} u_{m,p}(m/p)$. For each prime $q\mid m$, every term with $p\ne q$ is divisible by $q$ because $q\mid m/p$, while the $p=q$ term satisfies $u_{m,q}(m/q)\equiv 1\pmod q$. Hence $S\equiv 1\pmod q$ for every prime $q\mid m$, and since $m$ is squarefree, $m\mid (1-S)$. Writing $c=\binom{n-1}{m-1}$ and using~\eqref{eq:absorb}, we obtain
\[
\frac{1}{n}\binom{n}{m} - \sum_{p\mid m}\frac{u_{m,p}c}{p}
= \frac{c(1-S)}{m}\in\mathbb{Z}.
\]
Now fix a prime $p\mid m$. Since $m\ge 1$ and $p\mid m$, we have $(m-1)\bmod p = p-1$ and $\lfloor(m-1)/p\rfloor = m/p - 1$. By Lucas's theorem~\cite{lucas},
\[
\binom{n-1}{m-1} \equiv \binom{(n-1)\bmod p}{p-1}\binom{\lfloor(n-1)/p\rfloor}{m/p-1} \pmod p.
\]
If $p\nmid n$, then $(n-1)\bmod p < p-1$, so the first factor is $0$ and $p\mid\binom{n-1}{m-1}$. If $p\mid n$, then $(n-1)\bmod p = p-1$ and $\lfloor(n-1)/p\rfloor = n/p - 1$, giving $\binom{n-1}{m-1}\equiv \binom{n/p-1}{m/p-1}\pmod p$. In both cases $\frac{u_{m,p}}{p}\binom{n-1}{m-1}$ differs by an integer from $\frac{u_{m,p}}{p}\binom{n/p-1}{m/p-1}$ when $p\mid n$ and from $0$ when $p\nmid n$. Summing over $p\mid m$ and taking fractional parts yields the result.
\end{proof}

\section{Proof of Rowland's Conjecture 2}
Throughout this section, $p\ne 2$ is an odd prime, $m=2p$, $l=\lfloor\log_2 m\rfloor$, and $L = l+1$. Write $\operatorname{bit}_r(x) = \lfloor x/2^r\rfloor \bmod 2$ for the $r$-th binary digit of $x\ge 0$. Set
\[
Z := \{0\le r < L : \operatorname{bit}_r(m-1) = 0\},
\qquad
c(r) := \#\{0\le t < r : \operatorname{bit}_t(m-1) = 0\}.
\]
Since $p$ is odd, $m\equiv 2\pmod 4$, so $m$ ends in $10_2$ while $m-1$ ends in $01_2$, and $\operatorname{bit}_t(m-1)=\operatorname{bit}_t(m)$ for all $t\ge 2$. In particular, $0\notin Z$, $1\in Z$, $|Z| = |m|_0$, and $c$ is a bijection from $Z$ onto $\{0,1,\dots,|m|_0-1\}$. Define the bit-spread map
\[
\operatorname{spread}_m(j) := \sum_{r\in Z} \operatorname{bit}_{c(r)}(j)\, 2^r.
\]

\begin{lemma}\label{lem:spread}
Let $p\ge 1$ be an odd integer, $m=2p$, and $l=\lfloor\log_2 m\rfloor$. For every $0\le j < 2^{|m|_0}$,
\begin{equation}\label{eq:exact-spread}
\sum_{i=0}^{l} \left\lfloor \frac{j}{2^{|\bmodop(m,2^{i+1})|_0 - \delta_{i=1}}} \right\rfloor \operatorname{bit}_i(m)\, 2^i
= \operatorname{spread}_m(j)
\end{equation}
as an exact equality in $\mathbb{N}$.
\end{lemma}

\begin{proof}
We first identify the shift exponent at each $i\ge 1$ with $\operatorname{bit}_i(m)=1$ (note $\operatorname{bit}_0(m)=0$). Put $x_i = \bmodop(m,2^{i+1})$. Since $\operatorname{bit}_i(m)=1$, we have $2^i\le x_i < 2^{i+1}$, so $\lfloor\log_2 x_i\rfloor = i$, and the binary digits of $x_i$ at positions $0,\dots,i$ agree with those of $m$. Because $\operatorname{bit}_i(x_i)=1$, $|x_i|_0$ counts the zeros of $m$ in $\{0,\dots,i-1\}$. For $i=1$ this gives $|x_1|_0 - 1 = 1 - 1 = 0 = c(1)$. For $i\ge 2$, comparing $\{0,\dots,i-1\}$ for $m$ and $m-1$ exchanges the zero at $0$ for the zero at $1$ and leaves positions $\ge 2$ unchanged, so $|x_i|_0 = c(i)$. Thus the left-hand side of~\eqref{eq:exact-spread} is
\[
\sum_{\substack{1\le i < L\\ \operatorname{bit}_i(m)=1}} \left\lfloor \frac{j}{2^{c(i)}} \right\rfloor 2^i.
\]

Next we prove by induction on $R\ge 2$ the telescoping identity
\begin{equation}\label{eq:telescope}
\sum_{\substack{1\le i < R\\ \operatorname{bit}_i(m)=1}} 2^{i - c(i)} = 2^{R - c(R)}.
\end{equation}
For $R=2$, the only term is $i=1$ with $c(1)=0$, while $c(2)=1$, giving $2^1 = 2^{2-1}$. For the step from $R\ge 2$ to $R+1$, we have $\operatorname{bit}_R(m-1)=\operatorname{bit}_R(m)$. If $\operatorname{bit}_R(m)=1$, then $c(R+1)=c(R)$ and adding $2^{R-c(R)}$ doubles the sum to $2^{R+1-c(R+1)}$; if $\operatorname{bit}_R(m)=0$, then $c(R+1)=c(R)+1$ and neither side changes.

Now expand $j = \sum_{r\in Z} \operatorname{bit}_{c(r)}(j)\, 2^{c(r)}$ (valid since $j < 2^{|Z|}$). For any $e\ge 0$,
\[
\left\lfloor \frac{j}{2^e} \right\rfloor = \sum_{\substack{r\in Z\\ c(r)\ge e}} \operatorname{bit}_{c(r)}(j)\, 2^{c(r)-e}.
\]
Substituting $e=c(i)$ and swapping the order of summation gives
\[
\sum_{\substack{1\le i < L\\ \operatorname{bit}_i(m)=1}} \left\lfloor \frac{j}{2^{c(i)}} \right\rfloor 2^i
= \sum_{r\in Z} \operatorname{bit}_{c(r)}(j)\, 2^{c(r)}
  \sum_{\substack{1\le i < L\\ \operatorname{bit}_i(m)=1,\, c(i)\le c(r)}} 2^{i - c(i)}.
\]
Fix $r\in Z$. Since $\operatorname{bit}_r(m-1)=0$, $c(i) > c(r)$ whenever $i > r$. For $r=1$ we have $c(1)=0$ and the only qualifying $i\ge 1$ is $i=1$, giving $2^{0}\cdot 2^{1-0}=2^1$. For $r\ge 2$ we have $\operatorname{bit}_r(m)=\operatorname{bit}_r(m-1)=0$, so the inner condition is precisely $1\le i < r$ with $\operatorname{bit}_i(m)=1$; by~\eqref{eq:telescope} the inner sum is $2^{r-c(r)}$, and multiplying by $2^{c(r)}$ yields $2^r$. Summing over $r\in Z$ gives $\operatorname{spread}_m(j)$.
\end{proof}

\begin{theorem}[Rowland's Conjecture 2]\label{thm:conj2}
Let $p\ne 2$ be a prime, $m=2p$, $l=\lfloor\log_2 m\rfloor$, and $n\ge 1$. Then $D_p(n)$ in~\eqref{eq:rowland-expr} is an integer, and the following are equivalent:
\begin{enumerate}
\item[(i)] $D_p(n)$ is odd;
\item[(ii)] $\binom{n-1}{2p-1}$ is odd;
\item[(iii)] $(n-1)\mathbin{\&}(2p-1) = 2p-1$;
\item[(iv)] there exists $0\le j < 2^{|2p|_0}$ satisfying~\eqref{eq:rowland-cong}.
\end{enumerate}
Consequently,
\[
\fracpart\!\left(\frac{1}{n}\binom{n}{2p}\right)
= \fracpart\!\left(\frac{(p+1)(n_1-1)}{2p}\delta_{p\mid n}
  + \frac{1}{2}\delta_{(n-1)\mathbin{\&}(2p-1)=2p-1}\right).
\]
\end{theorem}

\begin{proof}
By~\eqref{eq:absorb}, $\frac{2}{n}\binom{n}{2p} = \frac{1}{p}\binom{n-1}{2p-1}$, so
\[
p\, D_p(n) = \binom{n-1}{2p-1} - T,
\qquad T := (p+1)(n_1 - 1)\delta_{p\mid n}.
\]
By the proof of Theorem~\ref{thm:sqfree} (Lucas's theorem modulo $p$ applied to $m=2p$), we have $p\mid\binom{n-1}{2p-1}$ when $p\nmid n$, while when $p\mid n$ we have $\binom{n-1}{2p-1}\equiv \binom{n/p-1}{1} = n/p-1\equiv (p+1)(n_1-1)\pmod p$. Hence $p\mid(\binom{n-1}{2p-1}-T)$ and $D_p(n)\in\mathbb{Z}$ (this integrality was already proved in~\cite[Section~3]{rowland} using Anton's theorem; Lucas's theorem gives the short derivation above).

Because $p$ is odd, $p+1$ is even and therefore $T$ is even. Reducing $p\, D_p(n) = \binom{n-1}{2p-1} - T$ modulo $2$ immediately gives (i)$\Leftrightarrow$(ii). Lucas's theorem modulo $2$ states that $\binom{a}{b}$ is odd if and only if every $1$-bit of $b$ is a $1$-bit of $a$, which is $a\mathbin{\&} b = b$; this gives (ii)$\Leftrightarrow$(iii).

For (iii)$\Leftrightarrow$(iv), put $L=l+1$. Since $2p-1 < 2^L$, condition (iii) depends only on $a := (n-1)\bmod 2^L$. Writing $t = a - (2p-1)$ when $a\mathbin{\&}(2p-1)=2p-1$ (no borrows occur in base $2$, so $t\mathbin{\&}(2p-1)=0$; conversely $a = t + (2p-1)$ when $t < 2^L$ and $t\mathbin{\&}(2p-1)=0$), we see that (iii) holds if and only if there exists $0\le t < 2^L$ with $t\mathbin{\&}(2p-1)=0$ and $n\equiv 2p+t\pmod{2^L}$. The map $j\mapsto \operatorname{spread}_{2p}(j)$ is a bijection from $\{0,\dots,2^{|2p|_0}-1\}$ onto $\{0\le t < 2^L : t\mathbin{\&}(2p-1)=0\}$, and by Lemma~\ref{lem:spread} it agrees with Rowland's sum. Thus (iii)$\Leftrightarrow$(iv).

Finally, $\frac{1}{n}\binom{n}{2p} = \frac{(p+1)(n_1-1)}{2p}\delta_{p\mid n} + \frac{1}{2}D_p(n)$, and $\frac{1}{2}D_p(n)$ differs from $\frac{1}{2}\delta_{D_p(n)\text{ odd}}$ by an integer, yielding the displayed formula for $\fracpart\bigl(\frac{1}{n}\binom{n}{2p}\bigr)$.
\end{proof}

\section{Periodicity and exact density of \texorpdfstring{$n\mid\binom{n}{m}$}{n | C(n, m)}}
For any squarefree integer $m\ge 1$, set
\[
L_p := \lfloor\log_p(m-1)\rfloor + 1,
\qquad
P_m := \prod_{p\mid m} p^{L_p},
\]
and write $d_{p,i}(m-1) := \lfloor (m-1)/p^i\rfloor \bmod p$ for the $i$-th base-$p$ digit of $m-1$.

\begin{theorem}\label{thm:density}
Let $m\ge 1$ be squarefree.
\begin{enumerate}
\item[(a)] For every $n\ge 1$, $\fracpart\bigl(\frac{1}{n+P_m}\binom{n+P_m}{m}\bigr) = \fracpart\bigl(\frac{1}{n}\binom{n}{m}\bigr)$, and $(n+P_m)\mid\binom{n+P_m}{m}$ if and only if $n\mid\binom{n}{m}$.
\item[(b)] The number of integers $n\in\{1,\dots,P_m\}$ satisfying $n\mid\binom{n}{m}$ is
\[
\#\left\{1\le n\le P_m : n\mid\binom{n}{m}\right\}
= \prod_{p\mid m}\left(p^{L_p} - \prod_{i=0}^{L_p-1}\bigl(p - d_{p,i}(m-1)\bigr)\right).
\]
Consequently, the natural density of $\{n\ge 1 : n\mid\binom{n}{m}\}$ is $\prod_{p\mid m}\bigl(1 - \prod_{i=0}^{L_p-1}(1 - d_{p,i}(m-1)/p)\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For each prime $p\mid m$, we have $m-1 < p^{L_p}$, so by Lucas's theorem~\cite{lucas} the residue $\binom{a}{m-1}\bmod p$ depends only on $a\bmod p^{L_p}$. Since $p^{L_p}\mid P_m$ for all $p\mid m$ and $m$ is squarefree, $\binom{n+P_m-1}{m-1}\equiv\binom{n-1}{m-1}\pmod m$. Combined with~\eqref{eq:absorb}, this gives (a).

For (b), shifting $a=n-1$ identifies $\{1\le n\le P_m : n\mid\binom{n}{m}\}$ with $\{0\le a < P_m : \forall p\mid m,\; p\mid\binom{a}{m-1}\}$. Because the moduli $p^{L_p}$ ($p\mid m$) are pairwise coprime, the Chinese remainder theorem factors the count as the product over $p\mid m$ of $\#\{0\le a < p^{L_p} : p\mid\binom{a}{m-1}\}$. By Lucas's theorem, $p\nmid\binom{a}{m-1}$ holds if and only if $d_{p,i}(m-1)\le d_{p,i}(a)$ for all $0\le i < L_p$. As the $L_p$ base-$p$ digits of $a\in\{0,\dots,p^{L_p}-1\}$ vary independently in $\{0,\dots,p-1\}$, there are $\prod_{i=0}^{L_p-1}(p-d_{p,i}(m-1))$ such residues, and subtracting from $p^{L_p}$ proves (b).
\end{proof}

\begin{corollary}\label{cor:2p-density}
Let $p\ne 2$ be a prime. Then $P_{2p} = 2^{\lfloor\log_2(2p)\rfloor+1} p^2$, and
\[
\#\left\{1\le n\le P_{2p} : n\mid\binom{n}{2p}\right\}
= \left(2^{\lfloor\log_2(2p)\rfloor+1} - 2^{|2p|_0}\right)(p^2 - p + 1).
\]
\end{corollary}

\begin{proof}
Since $p$ is odd, $2p$ is not a power of $2$, so $\lfloor\log_2(2p-1)\rfloor = \lfloor\log_2(2p)\rfloor$, and $2p-1 = 1\cdot p + (p-1)$ gives $L_p = 2$. At the prime $2$, each zero bit of $2p-1$ contributes a factor $2$ and each $1$-bit contributes $1$, giving $2^{|Z|} = 2^{|2p|_0}$. At the prime $p$, the digits of $2p-1$ are $d_{p,0}=p-1$ and $d_{p,1}=1$, giving $p^2 - (p-(p-1))(p-1) = p^2-p+1$.
\end{proof}

For $p=3$ ($m=6$), Corollary~\ref{cor:2p-density} gives $P_6 = 72$ and $(8-2)(9-3+1)=42$ multiples of $n$ in each period of length $72$ (density $7/12$), matching the explicit table of length $72$ in~\cite[Section~3]{rowland}.

\section*{Formal verification}
All theorems above are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0 in \texttt{Proofs/RowlandBinom.lean} (axiom check in \texttt{Proofs/Check/RowlandBinom.lean}) of
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{5138b3f4d59a89cfb0e72653433c93a55da67968}
\end{center}
The main declarations correspond to the results above as follows (the natural-density remark in Theorem~\ref{thm:density}(b) is the immediate ratio of the verified period count to $P_m$):
\begin{itemize}\raggedright\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
\item Theorem~\ref{thm:sqfree}: \texttt{fract\_choose\_div\_squarefree}, \texttt{fract\_choose\_div\_mul\_primes}.
\item Lemma~\ref{lem:spread}: \texttt{rowlandSum\_eq\_bitSpread}.
\item Theorem~\ref{thm:conj2}: \texttt{rowlandExpr\_isInt}, \texttt{rowlandExpr\_odd\_iff\_choose\_odd}, \texttt{odd\_choose\_iff\_and}, \texttt{rowland\_conjecture\_2}, \texttt{rowland\_fract\_2p}.
\item Theorem~\ref{thm:density}: \texttt{fract\_choose\_div\_periodic}, \texttt{dvd\_choose\_periodic}, \texttt{card\_dvd\_choose\_squarefree}.
\item Corollary~\ref{cor:2p-density}: \texttt{card\_dvd\_choose\_two\_mul\_prime}.
\end{itemize}
All names are in the \texttt{RowlandBinom} namespace.
Every theorem depends only on the standard Lean axioms \path{propext}, \path{Classical.choice}, and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude, Gemini, and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}